\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp variation bounds and equality cases for the centered maximal operator on finite paths},pdfauthor={PeiFeng Zeng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\lcm}{\operatorname{lcm}}
\title{Sharp variation bounds and equality cases for the centered maximal operator on finite paths}
\author{PeiFeng Zeng\\[1pt]\small Hunan University of Technology\\[-1pt]\footnotesize\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}\quad\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\date{}
\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
For the centered Hardy--Littlewood maximal operator on a path with $n$ vertices, we prove that the sharp total variation constant is $1-1/n$ for $3\le n\le 12$. Rational certificates bound a discrepancy on each initial segment. For arbitrary $n\ge 3$ we prove the same bound if each positive component of $|g|-\min |g|$ is unimodal, if $|g|$ has at most two local maximum plateaus, or if at most one output peak fails to meet $|g|$. We also allow multiple such peaks under explicit overlap conditions on their maximizing balls. In these cases the nonconstant real extremizers are, up to an overall sign, a nonnegative constant plus a positive spike at one endpoint. We give a quantitative remainder for the peak conditions and further sufficient criteria for the inequality alone.
\end{abstract}

\section{The path inequality}
Let $P_n$ have vertex set $I=\{0,\ldots,N\}$, where $N=n-1$ and $n\ge 3$, with edges between consecutive integers. Put $q=1-1/n$. For $i\in I$ and an integer $0\le r\le\max(i,N-i)$, write
\[
 B_{i,r}=I\cap[i-r,i+r],\qquad A_{i,r}h=\frac{1}{|B_{i,r}|}\sum_{j\in B_{i,r}}h(j).
\]
Larger radii merely repeat the whole path. For $g:I\to\R$ set
\[
 Mg(i)=\max_r A_{i,r}|g|,\qquad V(g)=\sum_{i=0}^{N-1}|g(i)-g(i+1)|.
\]
Thus a ball meeting a boundary is averaged over its actual vertices. In particular, this is not the centered operator on $\Z$ applied to a zero extension.

Write $C_{P_n}=\sup_{V(g)>0} V(Mg)/V(g)$. Gonz\'alez-Riquelme, Kova\v{c} and Madrid~\cite[Conjecture~5]{GKM} proposed that $C_{P_n}=q$. They proved the four-vertex result in Theorem~2 and reported computational evidence for five vertices in Observation~3, noting that their optimization need not certify a global maximum. They also reported numerical evidence for paths through $n=10$ and explained how a uniform bound by one on paths would imply the corresponding bound on $\Z$. We first state two results with different hypotheses. Sections~\ref{sec:transfer} and~\ref{sec:several} then use contact with the input to obtain a quantitative estimate, including cases in which the input has a positive valley between two peaks.

\begin{theorem}[Finite certificates]\label{thm:finite}
For $3\le n\le 12$ and every real $g$ on $P_n$,
\begin{equation}\label{eq:bound}
 V(Mg)\le qV(g).
\end{equation}
Equality holds precisely for
\begin{equation}\label{eq:class}
 g=\varepsilon(a\one+b\delta_j),\qquad a,b\ge 0,\quad \varepsilon\in\{-1,1\},\quad j\in\{0,N\},
\end{equation}
where $\one$ is constant one and $\delta_j$ is the indicator of $\{j\}$. In particular $C_{P_n}=q$ in this range.
\end{theorem}

\begin{theorem}[Unimodal positive components]\label{thm:analytic}
Let $n\ge 3$ and put $f=|g|-\min_I|g|$. Suppose that on each maximal interval of consecutive vertices where $f>0$, the function $f$ is nondecreasing up to some vertex and nonincreasing thereafter. Then \eqref{eq:bound} holds, with equality exactly as in \eqref{eq:class}. The constant is sharp within this class for each $n$.
\end{theorem}

The hypothesis allows plateaus, singletons, components meeting an endpoint and arbitrarily many components as $n$ grows. It does not require the peaks of $Mf$ to be peaks of $f$. The case $b=0$ in \eqref{eq:class} accounts for all constants; a ratio extremizer has $b>0$. We do not prove the conjecture for unrestricted inputs of arbitrary length.

\paragraph{Related work.}
Eriksson~\cite[Corollary~1.3]{E} reports exact certification of single-vertex attainment for all connected graphs on five vertices and for $K_{3,3}$, $K_{2,4}$ and $C_6$. On a path a zero-sum vector determines its edge flow uniquely by partial sums. We use this fact to check many choices of radii at once and to extract equality conditions from the same certificates. We make no priority claim for the overlapping bounds or for rational certification. The uncentered path theorem of Lu and Zhao~\cite[Theorem~7.1]{LZ} concerns a different family of averages.

Hagelstein, Kosz and Stempak~\cite[Theorems~1.1 and 2.2]{HKS} study centered maximal variation on the line, including a sharp estimate for separated constant pieces and a transference result between $\R$ and $\Z$. Their choice of intervals representing maxima and their estimates for contributions from individual pieces~\cite[Lemmas~3.1 and 3.2]{HKS} motivate our treatment of peaks. On a path the midpoint of a truncated ball need not be its center. Moreover, even within one positive component the heights may vary. We select an interval by its actual midpoint and use a common estimate at each valley to retain the factor $q$.

\paragraph{Reduction and sharpness.}
Throughout, set $m_0=\min_I |g|$, $f=|g|-m_0$ and $F=Mf$. Then
\begin{equation}\label{eq:norm}
 Mg=m_0\one+F,\qquad V(F)=V(Mg),\qquad V(f)=V(|g|)\le V(g).
\end{equation}
The last inequality is the reverse triangle inequality on each edge. For $\delta_0$ the smallest ball at $i$ reaching zero has radius $i$, so
\[
 M\delta_0(i)=\frac{1}{\min(2i+1,n)},\qquad V(M\delta_0)=1-1/n,\qquad V(\delta_0)=1.
\]
Reflection, nonnegative scaling and addition of a nonnegative constant to the spike prove sufficiency in \eqref{eq:class}. It remains in each case to bound $V(F)$ and show that a nonzero normalized input giving equality must be a single endpoint spike. We return to signs in Section~\ref{sec:signs}.

\section{Prefix certificates and equality}\label{sec:prefix}
Let $b_{i,r}$ be the uniform probability vector on $B_{i,r}$, so that $A_{i,r}f=b_{i,r}\cdot f$. For $1\le t\le N$ put
\[
 h_t=\one_{\{0,\ldots,t-1\}},\qquad d_t=f(t-1)-f(t),\qquad f=f(N)\one+\sum_{t=1}^N d_t h_t.
\]
Take a sign $s_i\in\{-1,1\}$ on every edge $(i,i+1)$, set $s_{-1}=s_N=0$ and $c_i=s_i-s_{i-1}$. Then
\begin{equation}\label{eq:dual}
 V(F)=\max_s\sum_{i=0}^N c_iF(i),\qquad \sum_{i=0}^N c_i=0,
\end{equation}
since the linear form is $\sum_{i=0}^{N-1}s_i(F(i)-F(i+1))$.

For a fixed $s$, choose one radius $r_i$ at each $c_i>0$. This tuple and $s$ constitute one \emph{case}. At each $c_i<0$ take weights $\lambda_{i,r}\ge0$ of sum one over $r$. Write
\begin{equation}\label{eq:weights}
 p=\sum_{c_i>0} c_i b_{i,r_i},\quad w=\sum_{c_i<0}(-c_i)\sum_r\lambda_{i,r}b_{i,r},\quad D_t=(p-w)\cdot h_t.
\end{equation}
A row of weights \emph{covers} the case if $|D_t|\le q$ for every $t$. The two vectors have equal total mass, so $(p-w)\cdot f=\sum_t D_td_t$.

\begin{proposition}\label{prop:prefix}
The bound $V(Mf)\le qV(f)$ for all nonnegative $f$ on a fixed path is equivalent to the existence of covering weights for every case. For a given $f$, choose $s$ attaining \eqref{eq:dual} and the positive radii attaining $F(i)$ at their respective centers. For any row covering that case one has
\begin{align}\label{eq:slack}
 qV(f)-V(F)={}&\sum_{t=1}^N(q|d_t|-D_td_t)\notag\\
 &+\sum_{c_i<0}(-c_i)\sum_r\lambda_{i,r}\big(F(i)-A_{i,r}f\big).
\end{align}
\end{proposition}
\begin{proof}
For these maximizing choices $V(F)=p\cdot f-\sum_{c_i<0}(-c_i)F(i)$. Add and subtract $w\cdot f$ to get \eqref{eq:slack}. Each summand is nonnegative, proving sufficiency.

For necessity, fix any case, even one whose positive radii might not simultaneously maximize. The possible vectors $D=(D_t)_{t=1}^N$ form a compact convex set $K$, the affine image of a product of simplices. If it misses $Q=[-q,q]^N$, take a closest pair $x\in K$, $y\in Q$ in Euclidean distance and set $d=x-y$. Varying each point along a segment in its own set and taking the right derivative of the squared distance gives
\[
 \min_{D\in K}D\cdot d=x\cdot d>y\cdot d=\max_{z\in Q}z\cdot d=q\sum_t|d_t|.
\]
Realize $d$ as the jumps of $f=\sum_t d_t h_t$ plus a constant large enough to make $f\ge0$. Minimizing over $D$ maximizes the average separately at each negative center. Thus
\[
 \min_{D\in K}D\cdot d=p\cdot f-\sum_{c_i<0}(-c_i)F(i)\le\sum_i c_iF(i)\le V(F),
\]
contradicting the bound. Only sufficiency is needed for the computation.
\end{proof}

\paragraph{Which jumps can survive?}
For a covered case record a signed set $T$ in increasing order of absolute value: include $+t$ if $D_t=q$ and $-t$ if $D_t=-q$. If equality holds for the maximizing choices, \eqref{eq:slack} says that every nonzero jump has its edge and direction in $T$. It need not use all of $T$. Also, every ball at a negative center with positive weight must itself maximize. For $e\in T$ put $x_e=|d_{|e|}|$, so that $d_{|e|}=\sgn(e)x_e$. With $L=\lcm(1,\ldots,n)$, each required ball $(i,r)$ and every competitor $(i,u)$ give the integer test
\begin{equation}\label{eq:test}
 v_e=L\sgn(e)(A_{i,r}h_{|e|}-A_{i,u}h_{|e|}),\qquad
 v\cdot x=L(A_{i,r}f-A_{i,u}f)\ge0.
\end{equation}
The constant term cancels, and each ball size divides $L$.

If a test is coordinatewise nonpositive, all its strictly negative coordinates must have $x_e=0$. Delete all coordinates so forced, restrict every test and repeat until stable. If at least two coordinates remain, test all pairs of rows: a strictly negative sum in every remaining coordinate forces $x=0$ by adding the two inequalities. These rules are only necessary conditions. They suffice here because the computation leaves only
\begin{equation}\label{eq:survivors}
 \varnothing,\qquad \{+1\},\qquad \{-N\}.
\end{equation}
The first forces constancy. With minimum zero, a nonzero jump on $+1$ alone gives $f=d_1\delta_0$, and one on $-N$ alone gives $f=-d_N\delta_N$.

\section{The finite verification}\label{sec:check}
We describe the complete acceptance test for the rational data. In particular neither floating point feasibility nor the realizability of the enumerated cases is assumed.

\paragraph{Order and coverage.}
Enumerate sign strings lexicographically with $-1<1$. Only for $n=12$, retain the lexicographically smaller string from each pair $s, -\operatorname{reverse}(s)$. Reflection carries a ball to one of the same radius, sends $d_t$ to $-d_{n-t}$ and preserves variation. It acts on the signs by this pairing, which has no fixed string since there are eleven edges. Thus every omitted maximizing choice is represented after reflection, and the alternatives in \eqref{eq:survivors} are preserved as a family.

Order the positive centers and the negative centers separately by increasing vertex. For each string start with all positive radius tuples, lexicographically ordered with each radius increasing from zero. The file for that path contains one JSON array per line, with one nonempty group per negative center. A group lists integer triples $[r,a,b]$ meaning weight $a/b$ on radius $r$. Require an allowed radius, $0<a\le b$, and exact sum one in each group. Unlisted radii carry no weight; repeated contributions add. Process the stream as follows:
\begin{enumerate}
\item While a tuple remains, read and validate one line. Require it to cover the first remaining tuple. Find all remaining tuples it covers.
\item For each such tuple form $T$ with this line, apply \eqref{eq:test} and the two deletion rules, and require \eqref{eq:survivors}. Remove all these tuples. Tuples with the same $T$ on this line use identical tests.
\item Advance to the next sign string only when none remain. Check the cumulative counts against the sum, over strings processed, of $\prod_{c_i>0}(1+\max(i,N-i))$. Require exact end of file after the last string.
\end{enumerate}
For example, for $n=3$ the first string $(-1,-1)$ gives $c=(-1,0,1)$. The first line \texttt{[[[2,1,1]]]} takes the whole path at vertex zero. For radii $0,1,2$ at vertex two the vectors $D$ are respectively $(-1/3,-2/3)$, $(-1/3,-1/6)$ and $(0,0)$. The line covers all three; only the first tuple has a tight edge, namely $-2$.

\paragraph{Exact interval tests.}
Compute $L A_{i,r}h_t$ by counting ball members below $t$ and multiplying by $L/|B_{i,r}|$. Put $B=Lq$, $P_t=Lp\cdot h_t$ and write $Lw\cdot h_t=Q_t/D$ with $D$ a common positive denominator of the listed weights. For $Q_t=kD+\rho$, $0\le\rho<D$, the integer $P_t$ satisfies
\begin{equation}\label{eq:box}
 |D_t|\le q\quad\Longleftrightarrow\quad k-B+\one_{\{\rho\ne0\}}\le P_t\le k+B.
\end{equation}
Indeed these are the ceiling and floor of $Q_t/D\mp B$, respectively. Only when $\rho=0$ can an endpoint be tight, the lower giving $-t$ and the upper $+t$.

For speed, split off the last three positive centers (all if fewer), writing $P_t=X_t+Y_t$ for the initial and final parts of the tuple. Each final tuple has a distinct bit, even for equal sums. For fixed initial tuple, subtract $X_t$ from both bounds of \eqref{eq:box}. In a sorted list of distinct $Y_t$ values, the bits with $Y_t$ at most the upper bound minus the set of bits strictly below the lower bound give exactly the allowed bits. Intersect these sets over $t$ and with the remaining bits. Record endpoint ties only for bits in this final intersection. This implements the preceding enumeration with integer arithmetic.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|rrr|rrr|rr}
$n$ & Strings & Cases & Lines & $|T|=0$ & $|T|=1$ & $|T|\ge2$ & $+1$ & $-N$\\\hline
3&4&17&4&13&4&0&2&2\\
4&8&70&14&64&6&0&2&2\\
5&16&297&37&283&14&0&4&4\\
6&32&1,404&111&1,360&44&0&4&4\\
7&64&6,799&307&6,695&102&2&8&8\\
8&128&35,154&896&34,792&347&15&8&8\\
9&256&183,753&2,541&181,869&1,808&76&16&16\\
10&512&1,034,212&7,234&1,021,732&11,995&485&16&16\\
11&1,024&5,874,849&20,804&5,857,593&17,160&96&32&32\\
12&1,024&17,658,405&30,268&17,587,262&68,775&2,368&0&32\\\hline
Total&3,068&24,794,960&62,216&24,691,663&100,255&3,042&92&124
\end{tabular}
\end{center}
The three middle counts classify cases at first coverage, before deletion. The last two count cases left with the indicated singleton after deletion, not functions. Every other case reduces to the empty set. The asymmetry for $n=12$ is due to reflection.

Only five cases require adding two tests, all for $n=11$ with $T=(-5,+6)$. Here are the one-based line numbers in \texttt{P11.jsonl} and the two tests, in that coordinate order:
\[
\begin{array}{r|rr|r}
\text{Lines}&v&v'&v+v'\\\hline
10811,12463,15148&(10500,-12600)&(-12600,5880)&(-2100,-6720)\\
18361&(10500,-12600)&(-12600,9576)&(-2100,-3024)\\
18482&(7700,-9240)&(-8640,7200)&(-940,-2040)
\end{array}
\]
Thus every case is covered and the reduction always gives \eqref{eq:survivors}. Proposition~\ref{prop:prefix} and the jump argument prove the normalized assertion of Theorem~\ref{thm:finite}. The remaining sections do not use these computations.

\section{Representing the output peaks}\label{sec:peaks}
Assume the hypothesis of Theorem~\ref{thm:analytic} and $f\not\equiv0$. Select one maximizer $t$ in each positive component of $f$. Call it an \emph{anchor}, put $H_t=f(t)$, and let $S=\sum_t H_t$. In sums involving $H_t$ the index runs only over anchors. Unimodality gives
\begin{equation}\label{eq:input}
 V(f)=2S-f(0)-f(N).
\end{equation}
Indeed a rise from zero to $H_t$ and a fall to zero contribute $2H_t$, with the missing parts at the two endpoints subtracted. Also, for $h>0$ every component of $\{f\ge h\}$ contains the chosen anchor of its positive component: the superlevel set there is an interval containing every maximizer.

A plateau is a maximal constant interval of vertices. A peak is a plateau higher than its neighboring plateaus, using just one comparison at an endpoint. Define valleys by reversing the inequality. The output $F$ is nonconstant: it takes the value $\max f$ at a maximizer of $f$, and at any lower vertex every ball contains that vertex and has strictly lower average. List the peak heights of $F$ from left to right as $P_1,\ldots,P_k$. Choose a vertex $y_i$ of the intervening valley between peaks $i$ and $i+1$. Summing along the monotone runs gives
\begin{equation}\label{eq:output}
 V(F)=2\sum_{i=1}^k P_i-2\sum_{i=1}^{k-1} F(y_i)-F(0)-F(N).
\end{equation}
This includes the case where an endpoint itself is a peak. Divide the real interval $[0,N]$ into peak cells by removing the chosen $y_i$. Each cell contains its peak, is open at any bounding valley, and includes a path endpoint if it reaches one.

An output peak need not have a high input point in its cell. For $f=(0,1,0,0,0,1,0)$, for instance, $F(2)=F(4)=1/3$ but $F(3)=2/5$ and $f(3)=0$. The following alternative addresses such peaks.

\begin{lemma}\label{lem:represent}
For a peak of height $P$, either its cell contains an anchor $t$ with $H_t\ge P$, or the cell has two bounding valleys $u<v$ and there is an integer interval $[l,r]\subseteq I$ with midpoint $z=(l+r)/2\in(u,v)$ and average at least $P$, containing anchors $s,t$ with
\[
 l\le s<u<v<t\le r,\qquad H_s,H_t\ge P.
\]
\end{lemma}
\begin{proof}
Take a maximizing ball at a peak vertex $p$. Its actual midpoint belongs to the cell. For an untruncated ball it is $p$. For a left-truncated prefix $[0,r]$ the midpoint is $r/2\ge p$, and every integer $j$ between $p$ and $r/2$ realizes that same prefix with radius $r-j$. Thus no bounding valley can intervene or be the midpoint. A suffix is symmetric, and the whole path is available at every vertex.

Among all intervals with integer endpoints in $I$ and midpoint in the cell, maximize the average, breaking ties by greatest length. Write $[l,r]$ for the result and $P'\ge P$ for its average. We allow half-integer midpoints in this selection only. Both endpoint values are at least $P'$, and each immediate exterior neighbor, if present, has value strictly below $P'$. Otherwise removing a low endpoint increases the average (a singleton cannot have a low endpoint), or adjoining a high neighbor preserves or increases it and increases length. Either move shifts the midpoint by half a unit. If the new midpoint leaves the cell it must land exactly on an integer bounding valley. The new interval would then be an admissible centered ball there of average at least $P'$, which is impossible.

Consequently the components of $\{f\ge P'\}$ containing $l$ and $r$ lie inside $[l,r]$: the exterior neighbors prevent extension. Each contains an anchor of height at least $P'$. A bounding valley $y$ satisfies $f(y)\le F(y)<P$, so neither component can cross it. If there is no high anchor in the cell, the component at $l$ must lie strictly to its left since $l\le z$, and the one at $r$ strictly to its right since $r\ge z$. This requires both valleys and gives the stated order.
\end{proof}

\section{A common potential at the valleys}\label{sec:potential}
For integers $0\le a<y<b\le N$ put
\begin{align*}
 \theta_{ab}(x)&=\frac{x-a+1/2}{b-a+1},\\
 C_{ab}&=q\left(\sum_{j\le a}H_j+\sum_{a<j<b}(1-\theta_{ab}(j))H_j\right),\\
 L_{ab}(y)&=C_{ab}+\theta_{ab}(y)F(y),\qquad
 W(y)=\max_{0\le a<y}\ \min_{y<b\le N} L_{ab}(y).
\end{align*}
Both indices range over all available integers, not just anchors. We use the indicated order of optimization throughout. The role of $W$ is to split a valley value between its two neighboring peaks. For a cell with left valley $u$ and right valley $v$, the desired inequality is
\begin{equation}\label{eq:cell}
 P\le F(u)-W(u)+W(v).
\end{equation}
Using the same $W$ on both sides of a valley will make these estimates add exactly.

\begin{lemma}[Shortening the interval]\label{lem:short}
If $a<s<y$ and $s$ is an anchor with $H_s\ge F(y)$, then $L_{sb}(y)\ge L_{ab}(y)$. If $y<t<b$ and $t$ is an anchor with $H_t\ge F(y)$, then $L_{at}(y)\le L_{ab}(y)$.
\end{lemma}
\begin{proof}
On moving $a$ to $s$, every coefficient in $C$ is nondecreasing: the intermediate coefficient before multiplication by $q$ is $(b-j+1/2)/(b-a+1)$ and becomes one at or before the new left endpoint. Hence $C_{sb}-C_{ab}\ge q\theta_{ab}(s)H_s$. On the other hand,
\[
 \theta_{ab}(y)-\theta_{sb}(y)=\frac{s-a}{b-a+1}\frac{b-y+1/2}{b-s+1}\le q\theta_{ab}(s).
\]
The second factor is $1-(y-s+1/2)/(b-s+1)\le q$ since $y-s\ge1$ and $b-s+1\le n$. For a move of $b$ to $t$, the intermediate coefficients decrease since $\theta_{at}(j)\ge\theta_{ab}(j)$ for $a<j<t$, and terms from $t$ onward disappear. Thus $C_{ab}-C_{at}\ge q(1-\theta_{ab}(t))H_t$, while
\[
 \theta_{at}(y)-\theta_{ab}(y)=\frac{b-t}{b-a+1}\frac{y-a+1/2}{t-a+1}\le q(1-\theta_{ab}(t))
\]
by $t-y\ge1$ and $t-a+1\le n$. In each case the change in $C$ dominates the opposing change in the term involving $F(y)$.
\end{proof}

\subsection*{An interval spanning both valleys}
Suppose the second alternative of Lemma~\ref{lem:represent} holds. In $W(u)$ choose a maximizing $a$. We may take $a\ge s$: otherwise replacing $a$ by $s$ does not decrease any term in the minimum, by Lemma~\ref{lem:short} and $H_s\ge P>F(u)$. For this same $a$ choose a minimizing $b>v$ at $v$. We may take $b\le t$ by the second part of that lemma, since $H_t>F(v)$. We now have $W(u)\le L_{ab}(u)$ and $W(v)\ge L_{ab}(v)$. The common $C_{ab}$ cancels, giving
\begin{equation}\label{eq:common}
 F(u)-W(u)+W(v)\ge(1-\theta_{ab}(u))F(u)+\theta_{ab}(v)F(v).
\end{equation}
Let $R=(r-l+1)/2$. Since $u<z$, the ball at $u$ of radius $r-u$ contains $[l,r]$ and has size at most $2(r-u)+1=2(R+z-u)$. The analogous ball at $v$ has radius $v-l$. Nonnegativity gives
\[
 F(u)\ge\frac{RP}{R+z-u},\qquad F(v)\ge\frac{RP}{R+v-z}.
\]
Now $l\le a<u<z<v<b\le r$, so $R\ge b-z+1/2$ and $R\ge z-a+1/2$. For $R\ge A$ and $d\ge0$ one has $(A+d)R/(R+d)\ge A$, by subtracting $A$ and obtaining $d(R-A)/(R+d)$. Apply this twice to get
\[
 \frac{(b-u+1/2)R}{R+z-u}\ge b-z+1/2,\qquad
 \frac{(v-a+1/2)R}{R+v-z}\ge z-a+1/2.
\]
The right sides sum to $b-a+1$. Substitution into \eqref{eq:common} proves \eqref{eq:cell}, using only integer-centered balls at the valleys.

\subsection*{An anchor inside the cell}
Suppose $t$ is an anchor in the cell with $H_t\ge P$. Write $S_{<t}=\sum_{j<t}H_j$ and $S_{\le t}=S_{<t}+H_t$. When the respective valleys exist, we claim
\begin{equation}\label{eq:inside}
 F(u)-W(u)\ge -qS_{<t}+\frac{H_t}{2n},\qquad W(v)\ge qS_{\le t}+\frac{H_t}{2n}.
\end{equation}
For the first inequality, try $b=t$ for each $a<u$ in $W(u)$. We have $C_{at}\le qS_{<t}$ and the ball just reaching $t$ gives $F(u)\ge H_t/(2(t-u)+1)$. Therefore
\[
 F(u)-L_{at}(u)\ge -qS_{<t}+\frac{t-u+1/2}{t-a+1}\frac{H_t}{2(t-u)+1}
 =-qS_{<t}+\frac{H_t}{2(t-a+1)}.
\]
This bound is at least the desired one uniformly in $a$, and $W(u)\le\max_{a<u}L_{at}(u)$. For the second inequality try $a=t$ and choose $b>v$ minimizing $L_{tb}(v)$. Then
\begin{align}\label{eq:right}
 W(v)&\ge L_{tb}(v)\notag\\
 &=qS_{\le t}+q\sum_{t<j<b}(1-\theta_{tb}(j))H_j+\frac{v-t+1/2}{b-t+1}F(v)\notag\\
 &\ge qS_{\le t}+\frac{H_t}{2(b-t+1)}\ge qS_{\le t}+\frac{H_t}{2n},
\end{align}
using $F(v)\ge H_t/(2(v-t)+1)$. Adding \eqref{eq:inside} gives $qH_t+H_t/n=H_t\ge P$.

\subsection*{The boundary cells}
Put $E_i=(F(i)-qf(i))/2$ for $i=0,N$. For a missing left valley replace $F(u)-W(u)$ by $E_0$; for a missing right valley replace $W(v)$ by $qS+E_N$. We verify that \eqref{eq:inside} remains valid with these conventions. By Lemma~\ref{lem:represent} a boundary cell always has a suitable anchor $t$.

If $t$ is the first anchor, $f(j)\ge f(0)$ for $0\le j\le t$: either $f(0)=0$ or we are on the rising side of the first component. Averaging the prefix yields
\[
 F(0)\ge f(0)+\frac{H_t-f(0)}{t+1}\ge q f(0)+H_t/n.
\]
If there is an earlier anchor, $f(0)\le S_{<t}$ and $F(0)\ge H_t/n$ by the whole path. In both cases $E_0\ge -qS_{<t}+H_t/(2n)$. The reflected endpoint argument gives $E_N\ge -q(S-S_{\le t})+H_t/(2n)$, as needed. These are estimates of endpoints alone and require no symmetry of $W$. Both replacements apply if there is just one peak.

Summing the cell inequalities now gives
\[
 \sum_i P_i\le\sum_{i=1}^{k-1}F(y_i)+qS+E_0+E_N,
\]
since the two terms involving $W(y_i)$ cancel at each valley. By \eqref{eq:output} and \eqref{eq:input},
\[
 V(F)\le 2qS+2E_0+2E_N-F(0)-F(N)=q\big(2S-f(0)-f(N)\big)=qV(f).
\]
Unimodality is important here: two input peaks separated by a positive minimum would contribute less variation than two rises from zero and two falls to zero.

\section{Equality in the analytic bound}\label{sec:equality}
\subsection*{One output peak}
In this case the argument uses no shape restriction on the input. Let $H=\max f>0$ and choose $t$ with $f(t)=H$. Reflect if necessary so that some zero lies in $[0,t]$, and put $m=\min_{[t,N]}f$. The rise from that zero to $t$ and a subsequent fall to $m$ give $V(f)\ge 2H-m$. The whole path and the suffix $[t,N]$ give
\[
 F(0)\ge\frac{\sum_j f(j)}n\ge H/n,\qquad
 F(N)\ge m+\frac{H-m}{n-t}\ge m+\frac{H-m}{n}.
\]
By \eqref{eq:output}, $V(F)=2H-F(0)-F(N)\le q(2H-m)\le qV(f)$. Equality forces $\sum_j f(j)=H$, so $t$ is the only nonzero vertex. The zero to its left gives $t>0$. If $t<N$, then $m=0$ and the last suffix inequality is strict. Thus $t=N$ in this orientation.

\subsection*{At least two output peaks}
Every cell estimate was added with nonnegative slack, so equality forces equality in every cell, including all steps of \eqref{eq:right} for the first cell. Its anchor $t$ has $H_t>0$ and its right valley $v$ exists. Hence $b-t+1=n$, forcing $t=0$ and $b=N$. The sum over $t<j<b$ in \eqref{eq:right} must vanish; all its coefficients are strictly positive. There is no interior anchor. Also $F(v)=H_0/(2v+1)$. The ball of radius $v$ at $v$ has size at most $2v+1$ and contains both 0 and 1, so $f(1)=0$.

Apply the same first-cell argument afresh to the reflected input with the reflected anchors. It gives an anchor at $N$ and $f(N-1)=0$. This does not identify the reflected potential with the original one. Each positive component has an anchor, so the only possible input is $f=A\delta_0+B\delta_N$ with $A,B>0$.

Set $U=(A+B)/n$. For $i<N/2$ a ball can meet the left endpoint alone or both endpoints, but not the right endpoint alone. The smallest ball reaching zero gives $F(i)=\max(U,A/(2i+1))$ there. For $i>N/2$ the formula is $\max(U,B/(2(N-i)+1))$. At an integer midpoint $F=U$. If $n$ is even, at least one of the two middle values is $U$: otherwise both $A$ and $B$ exceed $(n-1)U$, contradicting $A+B=nU$. The two monotone parts thus have common minimum $U$. Writing $x_+=\max(x,0)$ gives
\[
 V(F)=(A-U)_++(B-U)_+< A+B-U=qV(f).
\]
Indeed $V(f)=A+B$ since $n\ge3$, and the amount subtracted from $A+B$ is $\min(A,U)+\min(B,U)>U$ because both heights are positive and $\max(A,B)\ge nU/2>U$. This rules out equality with several output peaks.

\section{Real inputs}\label{sec:signs}
For either theorem, equality in \eqref{eq:bound} requires both $V(F)=qV(f)$ and $V(|g|)=V(g)$ by \eqref{eq:norm} and $q>0$. We have proved that $f$ is zero or a single positive endpoint spike. If $m_0>0$, equality in the reverse triangle inequality on every edge requires adjacent entries of $g$ to have the same sign. The path is connected, so this sign is global. If $m_0=0$, at most one vertex is nonzero. These are exactly \eqref{eq:class}, whose sufficiency was checked in Section~1. This completes both proofs.

\section{At most one noncontact peak}\label{sec:transfer}
We now impose a condition on the output, with no unimodality assumption on
the input. Use the plateaus and cells of Section~\ref{sec:peaks}. A peak of
$F$ is a \emph{contact peak} if $f=F$ somewhere on it, and a
\emph{noncontact peak} otherwise. Here $k$ counts only the contact peaks.
Choose one contact vertex $p_i$ on each, in increasing order, and put
\[
 p_0=0,\quad p_{k+1}=N,\quad H_i=f(p_i)=F(p_i)\quad(1\le i\le k),
 \qquad \mu_j=\min_{[p_j,p_{j+1}]} f\quad(0\le j\le k).
\]

\begin{theorem}\label{thm:transfer}
Let $n\ge3$. If $F$ has at most one noncontact peak, then
\begin{equation}\label{eq:transfer}
 V(Mg)=V(F)\le qV(f)-\frac{B}{n},\qquad
 B=\sum_{s\in I} f(s)-\sum_{i=1}^k H_i+\sum_{j=1}^{k-1}\mu_j\ge0.
\end{equation}
In particular, \eqref{eq:bound} holds, with equality precisely in
\eqref{eq:class}. No zero of $f$ between the first and last contact peaks
is required.
\end{theorem}

\begin{proof}
The estimate is immediate for $f\equiv0$. Otherwise $F$ is nonconstant.
We first locate any noncontact peak of height $P$. Take a vertex $x$ on it
and a maximizing ball $[a,b]$ at $x$. Since $f<P$ throughout its cell, the
ball must contain a bounding valley, say $v<x$ after reflection. Then $a>0$:
otherwise $v$ could realize the same prefix. The ball of radius $v-a$ at
$v$ is an initial part of $[a,b]$ (if $b<N$, use $2v-a<2x-a=b$).
Its average is strictly below $P$, so the remaining part contains a vertex
with $f>P$. Thus a right bounding valley $w$ exists and $w<b$. Applying
the same argument from the right gives
\[
 0<a<v<x<w<b<N,\qquad a+b=2x.
\]
In particular the first and last peaks are contact peaks.

\paragraph{Variation on the gaps.}
Call $[p_j,p_{j+1}]$ gap $j$. For the end gaps let $v_0=0$, $v_k=N$;
for each interior gap with no noncontact peak choose a vertex $v_j$ of its
unique intervening valley. Call all these gaps ordinary and put $G_j=F(v_j)$.
The only possible exception is an interior gap $e$ containing the noncontact
peak above; there put $G_e=F(v)+F(w)-P$. Write $\omega_0=\omega_k=1$ and
$\omega_j=2$ otherwise. Set
\[
 J=\sum_{i=1}^k(2H_i-\mu_{i-1}-\mu_i).
\]
Let $T_j$ be the variation of $f$ on gap $j$ minus the sum of $H_i-\mu_j$
over $i\in\{j,j+1\}\cap\{1,\ldots,k\}$. Passing through a minimizer gives
$T_j\ge0$. By addition and \eqref{eq:output},
\begin{equation}\label{eq:transfer-gaps}
 V(f)=J+\sum_j T_j,\qquad
 qV(f)-V(F)=\sum_j D_j-J/n,\qquad
 D_j=\omega_j(G_j-\mu_j)+qT_j.
\end{equation}

\paragraph{Grouping from a zero.}
Choose $h$ with $\mu_h=0$ and write $U=\sum_{s\in I}f(s)$. The identity
\[
 J+B=U+\sum_{i=1}^h(H_i-\mu_{i-1})+\sum_{i=h+1}^k(H_i-\mu_i)
\]
also holds for $h=0,k$. Assign $U$ to gap $h$ and skip any empty sum.
For the last sum start at
$s=h+1$ and choose $j\in[s,k]$ minimizing $\mu_j$. Assign terms $s,\ldots,j$
to gap $j$ and restart at $j+1$ until done. For the first sum use the
reflected rule, starting at $p_h$ and choosing among gaps $0,\ldots,h-1$.
No gap is used twice.

For every ordinary gap set $R_j=G_j-\mu_j\ge0$, even if unused. If $e$
exists, put
\[
 t=\mu_e,\qquad X=F(v)-t,\qquad Y=F(w)-t,\qquad d=t-G_e,
 \qquad P-t=X+Y+d.
\]
Both $X,Y$ are nonnegative. Set $R_e=X$ for a group moving right or for
$e=h$, $R_e=Y$ for a group moving left, and $R_e=0$ if unused. Then
\begin{equation}\label{eq:transfer-groups}
 n\sum_{j=0}^k R_j\ge J+B.
\end{equation}
Indeed $nR_h\ge U$ by the whole path. For a group moving right, $f\ge\mu_j$
on $[p_s,N]$. At $v_j$ (at $v$ if $j=e$) take the ball with left endpoint
$p_s$. It contains $p_s,\ldots,p_j$, so
\[
 nR_j\ge\sum_{i=s}^j(H_i-\mu_j)\ge\sum_{i=s}^j(H_i-\mu_i).
\]
Reflection gives the other direction.

On ordinary gaps the difference $D_j-R_j$ is
\[
 S_j=(\omega_j-1)(G_j-\mu_j)+qT_j\ge0.
\]
Thus it remains to show, when $e$ exists, that the ordinary gaps together
provide at least $C=(R_e+2d)_+$, since $D_e=-2d+qT_e$.

\paragraph{Splitting the deficit.}
Suppose $C>0$. Write $L=b-a+1$, $\ell=x-v$ and $r=w-x$. The two balls
\[
 [a,b-2\ell]\quad\text{at }v,\qquad [a+2r,b]\quad\text{at }w
\]
overlap: otherwise both averages are less than $P$ and any uncovered
vertices lie between the valleys, where $f\le P$. Denote the overlap by
$K=[a+2r,b-2\ell]$. Let $\delta_L,\delta_R$ be the maxima of $(t-f(i))_+$
over $i\in K$ with $i<p_e$, respectively $i>p_{e+1}$, taking empty maxima
as zero. There is no shortfall on gap $e$. Each of these two sets has at
most $L/2-1$ vertices, since $p_e<x<p_{e+1}$ and at least two vertices
are removed from each end of $[a,b]$. Thus, with $\gamma=1/2-1/n$,
\[
 E=\frac1L\sum_{i\in K}(t-f(i))_+\le\gamma(\delta_L+\delta_R).
\]
Adding the sums of $f-t$ on the two balls and subtracting the overlap gives
\begin{equation}\label{eq:transfer-overlap}
 X+Y+d\le (1-2\ell/L)X+(1-2r/L)Y+E,\qquad d\le E.
\end{equation}
If gap $e$ was used moving right or $e=h$, then $f\ge t$ on $[p_e,N]$,
so $\delta_R=0$. The ball at $w$ of radius $w-a$ contains $[a,b]$, adds
vertices only on the right and has length at most $L+2r$. Hence
$X+Y+d\le(1+2r/L)Y$. Adding this to \eqref{eq:transfer-overlap} yields
\[
 C=X+2d\le E\le\gamma\delta_L.
\]
In this case put $c_L=C$, $c_R=0$; for a group moving left use the
reflected construction. If $e$ was unused, split $C=2d$ into nonnegative
parts $c_L+c_R$ with
\[
 c_L\le\big(d+(\delta_L-\delta_R)/2\big)_+,\qquad
 c_R\le\big(d+(\delta_R-\delta_L)/2\big)_+.
\]
This is possible since the upper bounds sum to at least $2d$.

In every case a positive $c_L$ satisfies
\begin{equation}\label{eq:transfer-share}
 c_L\le q\delta_L,\qquad c_L\le 2(X+d),\qquad
 c_L\le X+d+(\delta_L-\delta_R)/2.
\end{equation}
Indeed, in the assigned case use $c_L=X+2d$, $X\ge0$ and
$d\le\gamma\delta_L$. In the unused case use $c_L\le2d$ and
$d+(\delta_L-\delta_R)/2\le q\delta_L-\delta_R/n$ by the bound on $E$.
The reflected inequalities hold for a positive $c_R$, with $Y$ replacing $X$.

\paragraph{Transfer to the left.}
Suppose $c_L>0$. Choose $i\in K$ with $i<p_e$ and $f(i)=c=t-\delta_L$,
possible by \eqref{eq:transfer-share}. Removing the ball $[a+2r,b]$ at
$w$ from $[a,b]$ leaves a left tail with
\[
 \sum_{s=a}^{a+2r-1}(f(s)-t)\ge L(X+d)+2rY\ge L(X+d)>0.
\]
Let $u$ be the last vertex of this tail for which
$\sum_{s=a}^{u-1}(f(s)-t)<L(X+d)$. Thus $f(u)>t$, and every prefix of
the tail ending at or after $u$ has sum of $f-t$ at least $L(X+d)$.
In particular $0<u<i<p_e$.

For $u\le z\le p_e$ the ball $[a,2z-a]$ has length $M=L-2(x-z)$.
It contains such a prefix, and any part beyond the tail lies in $K$ since
$z<v$. We claim
\begin{equation}\label{eq:transfer-prefix}
 M(F(z)-c)\ge L(X+d)+(M-L/2)_+(\delta_L-\delta_R).
\end{equation}
Indeed the tail ends before $x$, and its included prefix contributes at
least $L(X+d)$ to the sum of $f-c$. Split $[a,b]$ into equal halves by
counting half of $x$ in each. Beyond the tail, the included vertices in
the left half have $f\ge c$, and those in the right half have
$f\ge t-\delta_R$; both bounds hold at $x$ since $f(x)\ge t$.
The length included from the right half is $(M-L/2)_+$, giving the claim
even when $\delta_L<\delta_R$. The right side of \eqref{eq:transfer-prefix}
is at least $Mc_L$ at $M=0,L/2,L$ by \eqref{eq:transfer-share}, hence
throughout by piecewise linearity. Consequently
\begin{equation}\label{eq:transfer-lift}
 F(z)\ge c+c_L\qquad(u\le z\le p_e).
\end{equation}

In particular $F(i)>f(i)$, so $i$ lies strictly inside an ordinary gap
$j<e$, with $\mu_j\le c$. We show $S_j\ge c_L$. If $v_j\ge u$, then
$j\ne0$ and \eqref{eq:transfer-lift} gives $G_j-\mu_j\ge c_L$.
Otherwise $v_j<u<i$, so $u$ also lies in gap $j$.

If a minimizer in this gap precedes $u$, pass through that minimizer,
$u$, $i$ and the right contact vertex in order. Relative to the path
through the minimizer alone this gives
\[
 T_j\ge2(f(u)-c)\ge2\delta_L,
\]
also for $j=0$. Thus $qT_j\ge c_L$. Otherwise all minimizers follow $u$.
For $j=0$ the descent from $u$ to a minimizer gives
$T_0\ge f(u)-\mu_0\ge\delta_L$, so $S_0=qT_0\ge c_L$.
For an interior gap, passing from the
left contact vertex through $v_j$, $u$ and a minimizer to the right contact
vertex gives $T_j\ge2(f(u)-f(v_j))_+\ge2(t-G_j)_+$. Hence
\[
 S_j\ge G_j-\mu_j+2q(t-G_j)_+\ge t-\mu_j\ge\delta_L\ge c_L.
\]
This proves the left transfer. Reflection provides $S_j\ge c_R$ for some
$j>e$ whenever $c_R>0$. The two gaps are necessarily distinct.

\paragraph{Conclusion and equality.}
Whether or not there is an exceptional gap, we have proved
$\sum_j D_j\ge\sum_j R_j$. Equations \eqref{eq:transfer-gaps} and
\eqref{eq:transfer-groups} give \eqref{eq:transfer}. By \eqref{eq:norm},
equality in \eqref{eq:bound} forces $B=0$. Then $f$ vanishes off the
chosen contact vertices. Consecutive such vertices have a strictly lower
output valley between them, so every positive component of $f$ is a
singleton. Theorem~\ref{thm:analytic} now gives \eqref{eq:class}, including
the signs. Conversely the functions in \eqref{eq:class} have no noncontact
peak and give equality by Section~1.
\end{proof}

\section{Two input peaks and several noncontact peaks}\label{sec:several}
The distinction between peaks of the input and peaks of the output matters
even on a path. All peaks below are maximal plateaus, with the one-sided
convention at an endpoint. A constant input needs no argument. We continue
to use the contact vertices and the remainder $B$ of Theorem~\ref{thm:transfer}.

\begin{proposition}\label{prop:two}
If $|g|$ has at most two peaks, then \eqref{eq:transfer} holds. Equality in
\eqref{eq:bound} is characterized by \eqref{eq:class}.
\end{proposition}
\begin{proof}
Each contact vertex lies on an input peak: the constant input plateau
through it cannot cross a lower bounding valley, and within the cell the
input is at most the contact height. Distinct contact peaks thus use
distinct input peaks. The first and last output peaks are contact peaks by
Section~\ref{sec:transfer}; if there is only one, there is nothing to show.
Otherwise both input peaks are used and all noncontact peaks lie between them.

In each noncontact cell take a longest interval of maximum average among
intervals with integer endpoints and midpoint in that cell. The first two
paragraphs of the proof of Lemma~\ref{lem:represent} use no unimodality.
If the average is $P'$ and the peak height is $P$, both endpoints have
input at least $P'\ge P$, and the immediate exterior neighbors, if present,
have input below $P'$. Since $f<P$ in the cell, the endpoints lie on
opposite sides of it. The two components of $\{f\ge P'\}$ meeting them
each contain an input peak. Thus the endpoints are the outer boundaries
of the components containing the same two input peaks for every such cell.

Suppose two cells give intervals $I_1,I_2$ with $P'_1\ge P'_2$.
Then $I_1\subseteq I_2$, with $f\ge P'_2$ on $I_2\setminus I_1$.
Adjoin these vertices one at a time at either end, keeping an interval.
Every intermediate average is at least $P'_2$. The midpoint moves by half
a unit at each step and must pass through the bounding valley of the second
cell facing the first. The interval at that step is a ball centered at
the valley, contradicting its output value below $P_2\le P'_2$.
There is at most one noncontact peak, so Theorem~\ref{thm:transfer} applies.
\end{proof}

\subsection*{An overlap condition}
Choose one vertex on every intervening valley, consistently on a shared
valley. For each noncontact peak choose a vertex $x$ and a maximizing ball
$[a,b]$ there. Write $v,w$ for its left and right valleys and
$\ell=x-v$, $r=w-x$. The local proof in Section~\ref{sec:transfer} gives
$0<a<v<x<w<b<N$ and $a+b=2x$ without any restriction on the other peaks.
Fix a minimizer $s_j$ of $f$ in each interior contact gap $[p_j,p_{j+1}]$.

\begin{theorem}\label{thm:overlap}
For every consecutive pair in the subsequence of noncontact peaks, write
the right peak's data with primes and the two gap indices as $e,e'$.
Suppose the choices above can be made
so that each pair satisfies either
\begin{align}
 & b-2\ell\le a',\qquad b\le a'+2r', \tag{A}\label{eq:tails}\\
\intertext{or}
 & a'\ge v,\quad b\le w',\quad s_j\notin(a',b)
   \quad(e\le j\le e'). \tag{B}\label{eq:minima}
\end{align}
Then \eqref{eq:transfer} holds and equality in \eqref{eq:bound} is given
by \eqref{eq:class}. In particular it suffices that consecutive chosen
balls intersect in at most three vertices.
\end{theorem}
\begin{proof}
The last assertion follows from \eqref{eq:tails}: each ball has at least
five vertices, so intersection in at most three rules out containment and
gives $b\le a'+2$. Both conditions imply $a'\ge v$ and $b\le w'$, since
$b-2\ell=2v-a>v$ and $a'+2r'=2w'-b'<w'$.
No pair can share a valley $w=v'$. Indeed, removing the ball at $v$ with
left endpoint $a$ leaves a tail of average strictly above the first peak.
Some input in $(w,b]$ therefore exceeds that peak, and $b\le w'$ implies
the second peak is higher. Reflection gives the opposite inequality.
Thus each interior gap contains at most one noncontact peak. Call a gap
with one such peak exceptional, and all other gaps ordinary.

\paragraph{Accounting for several gaps.}
In each exceptional gap $e$ use its own $G_e,X,Y,d$ as in
Section~\ref{sec:transfer}. The variation identity \eqref{eq:transfer-gaps}
and grouping estimate \eqref{eq:transfer-groups} are unchanged: the former
adds the variation gap by gap, and the latter uses just the first or last
valley in each selected gap. In particular if $e=h$, take $R_e=X$;
if $e$ is unused take $R_e=0$. Here we separate the contribution $qT_j$
from the surplus, unlike the convention for $S_j$ in the preceding section:
\[
 S_j=\big(\omega_j(G_j-\mu_j)-R_j\big)_+,\qquad
 C_j=\big(R_j-\omega_j(G_j-\mu_j)\big)_+.
\]
Thus $D_j-R_j=S_j+qT_j-C_j$. Only exceptional gaps can have $C_e>0$,
and there $C_e=(R_e+2d)_+$. Split each positive $C_e$ into left and right
shares by the construction leading to \eqref{eq:transfer-share}. The
construction uses just the peak ball, its two valleys and the lower bound
on the input on the selected side if the gap was used. Neither it nor
\eqref{eq:transfer-lift} requires the receiving gap to be ordinary.

Assign each positive share to the gap containing its low vertex $i$ from
\eqref{eq:transfer-lift} or its reflection. This vertex is strictly inside
the receiving gap, since $F(i)>f(i)$ and it is not a path endpoint.
A share going right has $i\le b-2\ell\le w'$ if a next exceptional gap
exists, so it cannot go beyond that gap. The reflected statement holds on
the left. Consequently each gap receives at most one share from either
direction. We prove that their sum is at most $S_j+qT_j$, even if $C_j>0$.
Summing will then yield $\sum D_j\ge\sum R_j$ without using any share twice.

\paragraph{Ordinary receiving gaps.}
End gaps receive at most one share, already covered by the proof of
Theorem~\ref{thm:transfer}. On an ordinary interior gap a single share
requires at most $G_j-\mu_j+qT_j/2$. Indeed, the first case of the transfer
uses only $G_j-\mu_j$, the second only $qT_j/2$, and in the third
\[
 G_j-\mu_j+q(t-G_j)_+\ge q(t-\mu_j).
\]
For two shares denote the low vertex and prefix vertex for the share $c_-$
from the left by $i_-<u_-$, and those for $c_+$ from the right by
$u_+<i_+$. In either pair $f(u_\pm)-f(i_\pm)\ge c_\pm/q$.
With $s=s_j$, let $V^+,V^-$ denote total rises and total falls, respectively.
For any interior gap, splitting at its minimum gives
\begin{equation}\label{eq:split-jordan}
 T_j/2=V^+_{[p_j,s]}(f)+V^-_{[s,p_{j+1}]}(f).
\end{equation}
If $s\ge u_-$ or $s\le u_+$, the corresponding share needs only $qT_j/2$
by this identity. This covers \eqref{eq:minima}, since $u_-\le b$ and
$u_+\ge a'$. Otherwise $u_+<s<u_-$ and \eqref{eq:tails} gives
$i_-\le a'\le u_+<u_-\le b\le i_+$. Hence
\[
 T_j/2\ge f(u_+)-f(i_-)+f(u_-)-f(i_+)\ge(c_-+c_+)/q.
\]

\paragraph{A second high vertex.}
For an exceptional receiving gap we need a larger height difference.
For a leftward share $c_L>0$ choose a highest vertex $h$ of the source's
left tail $[a,a+2r-1]$. Since $a+2r\le i<p_e<x$, we have
$4r\le L-3\le qL$. The tail sum in Section~\ref{sec:transfer} and
\eqref{eq:transfer-share} give
\[
 f(h)-t\ge L(X+d)/(2r)\ge Lc_L/(4r)\ge c_L/q,\qquad
 f(h)-f(i)\ge 2c_L/q.
\]
Use the reflected estimate for rightward shares.

\paragraph{Exceptional receiving gaps.}
Now use subscripts $j$ for the receiving peak and ball. Write $m=\mu_j$,
$p=P_j-m$ and $A=\min(F(v_j),F(w_j))-m$, where $P_j=F(x_j)$.
Since $R_j\le\max(F(v_j),F(w_j))-m$, we have $S_j\ge(3A-2p)_+$.
For shares from the left and right write $i_-<h_-$ and $h_+<i_+$ for
the pairs just constructed. Omit any absent pair and set its share to
zero. Both pairs lie in the receiving gap: $h_-\le w_j$ and $h_+\ge v_j$
by the two basic valley inequalities.

For an incoming left pair satisfying \eqref{eq:tails}, $i_-\le a_j$.
There is an input strictly above $P_j$ in $[a_j,v_j)$ by removing the
inner ball at $w_j$. Replace $h_-$ by a highest point in $[i_-,v_j)$.
This preserves the height difference: if the old $h_-$ was in $[v_j,w_j]$
its input was at most $P_j$. The replacement is strictly after $i_-$.
Use the reflected replacement for the right pair when applicable.

If $h_-\le s$, the rise before $s$ in \eqref{eq:split-jordan} covers the
left share. If $s\le h_+$, the fall after $s$ covers the right share.
The exception $s<h_-$ implies $s<v_j$: under \eqref{eq:tails} use the
replacement, and under \eqref{eq:minima} use $s<h_-\le b$ to get
$s\le a_j<v_j$, where $b$ is the left source's right endpoint.
Similarly $s>h_+$ implies $s>w_j$, so the two exceptions cannot coexist.

Suppose $s<h_-$. A vertex in $(s,v_j)$ has input at least $m+Z$, where
$Z=\max(p,f(h_-)-m)$. Under \eqref{eq:tails} this is the replacement;
otherwise $s\le a_j$, so use the high point in $[a_j,v_j)$ or $h_-$
itself if $f(h_-)>P_j$. The total fall $D=V^-_{[s,p_{j+1}]}(f)$ is at
least $Z-A$ by continuing to the valley of lower output. Also
$D\ge 2c_+/q$ and $Z\ge 2c_-/q$. These two lower bounds on the fall
need not come from disjoint intervals. Instead use
\[
 S_j+qT_j\ge(3A-2Z)_++2qD\ge q(Z+D)/2\ge c_-+c_+.
\]
For the middle inequality, $3qD\ge qZ$ if $A\le 2Z/3$; otherwise
$3qD+2(3A-2Z)\ge qZ$ follows from $D\ge Z-A$ and $q\le 2$.
The other exception follows by reflection. This proves the required sum
bound and hence \eqref{eq:transfer}. Equality in \eqref{eq:bound} again
forces $B=0$, so the last argument of Theorem~\ref{thm:transfer} applies.
\end{proof}

\paragraph{An alternative assignment test.}
Suppose each exceptional gap has only one noncontact peak, but do not
assume \eqref{eq:tails} or \eqref{eq:minima}. The calculation up to the
splitting of $C_e$ still applies. Each share may be sent to any ordinary
gap containing a vertex attaining the required positive shortfall on the
specified side of the overlap. If the shares can be assigned, even
fractionally, with total at most $S_j+qT_j$ at each such gap, summing
$D_j-R_j=S_j+qT_j-C_j$ proves \eqref{eq:transfer}. In particular distinct
ordinary receiving gaps suffice, by the single-share bound above.

The equality statement is not a classification for the stronger estimate
\eqref{eq:transfer}. For instance $f=(1,1,0)$ gives $F=(1,1,2/3)$ and
$B=1$. The stronger estimate is an equality but \eqref{eq:bound} is strict.

\section{Further sufficient conditions}\label{sec:criteria}
This section gives alternative tests for \eqref{eq:bound}. It does not
assert an equality classification for these tests. We start with two
criteria which do not count noncontact peaks within a gap.

\subsection*{Variable weights at input peaks}
Take one anchor on each input peak, rather than one per positive component.
The interval argument in Lemma~\ref{lem:represent} still gives its two
alternatives: each component at level $P'$ contains an input peak and
therefore its anchor. Choose one alternative in each cell. Start each
anchor weight $w_t$ at zero and raise it to the largest of the following
requirements imposed on it, not their sum. For a spanning interval with
anchors $s,t$ require $w_s\ge F(u)$ and $w_t\ge F(v)$. For an anchor $t$
inside a cell of height $P$ require
\[
 qw_t\ge P-A^--A^+,\qquad A^-=\frac{t-u+1/2}{t+1}F(u),\qquad
 A^+=\frac{v-t+1/2}{n-t}F(v).
\]
For a missing valley use $E_0$ or $E_N$ from Section~\ref{sec:potential}
in place of the corresponding $A^-$ or $A^+$.

\begin{proposition}
If $2\sum_t w_t\le V(f)+f(0)+f(N)$ then \eqref{eq:bound} holds.
\end{proposition}
\begin{proof}
Replace $H$ by $w$ in $C_{ab}$ and $W$. The shortening lemma only requires
the weight of the new endpoint to reach the corresponding valley height,
so the spanning calculation is unchanged. In the other case try $b=t$
at $u$ and $a=t$ at $v$ as in \eqref{eq:inside}. The coefficients of
$F(u),F(v)$ are at least the fractions defining $A^-,A^+$, respectively.
The weight terms together contribute at least $qw_t$, also with a missing
valley since earlier or later weights are nonnegative. Thus the same cell
inequalities hold. Summation gives
$V(F)\le q(2\sum_t w_t-f(0)-f(N))\le qV(f)$.
\end{proof}

\subsection*{Ordered maximizing balls}
Number all output peaks $1,\ldots,m$ and their intervening valleys
$y_1,\ldots,y_{m-1}$, adjoining $y_0=0,y_m=N$ even if an endpoint is a
peak. Choose a maximizing ball $[L_j,R_j]=[x_j-r_j,x_j+r_j]$ at a vertex
$x_j$ on each peak, using singletons for the first and last. These choices
are possible by the contact and nontruncation arguments of
Section~\ref{sec:transfer}. The case $m=1$ was proved in
Section~\ref{sec:equality}.

\begin{proposition}
Suppose $m\ge2$ and the left and right endpoint sequences are both
nondecreasing, with at least one strictly increasing. Then \eqref{eq:bound}
holds. More generally, keeping both sequences nondecreasing, one may
replace strict increase by the existence of a partition of
the integer interval $[x_1,x_m)$ into pieces $[u,v)$ each assigned to an
index $i<m$ satisfying $L_i\le u<L_{i+1}$ and $R_i<v\le R_{i+1}$.
\end{proposition}
\begin{proof}
If the right endpoints increase strictly, start at $u=x_1$. While $u<x_m$,
find the last $i$ with $L_i\le u$ and take $v=R_{i+1}$. Since $L_m=x_m$,
we have $i<m$ and $u<L_{i+1}\le v\le x_m$, with $R_i<v$. Restart at $v$;
the construction terminates by strict progress. For strictly increasing
left endpoints reflect the path, then reflect the pieces back, sending
$[u,v)$ to $[N-v,N-u)$ and $i$ to $m-i$.
For a given partition let $\Delta_i$ be the total
length assigned to $i$. Write $P_j(t)$ for the fraction of the $j$th ball
strictly below $t$. For integers $x_1<t\le x_m$,
\begin{equation}\label{eq:ordered}
 \sum_{i<m}\Delta_i P_i(t)\ge t-x_1,\qquad
 \sum_{i<m}\Delta_i P_{i+1}(t)\le t-x_1-1.
\end{equation}
Indeed, the uniform law on $[u,v)$ is to the right of the $i$th law,
and that on $[u+1,v+1)$ to the left of the next law. Both follow by
comparing corresponding endpoints and rounding down a common uniform
quantile on the half-open real intervals. Sum the resulting prefix counts.

At each interior valley take the ball of radius
$\max(0,r_i-y_i+x_i,r_{i+1}-x_{i+1}+y_i)$. Its endpoints are between
the respective endpoints of the neighboring balls by
$|r_i-r_{i+1}|\le x_{i+1}-x_i$. Its prefix $K_i$ therefore lies between
$P_i$ and $P_{i+1}$. Use singleton prefixes $K_0,K_m$ at the endpoints.
Give each valley mass $b_i=2$ except $b_0=b_m=1$. From each mass remove
$\lambda_i$ for a whole-path or suffix average, leaving $b_i-\lambda_i$ on $K_i$.
Put $a_j=x_j+1/2$. By reflecting if necessary, assume $a_m\ge n/2$;
the two inequalities in \eqref{eq:ordered} are interchanged by reflection
with $t$ replaced by $n-t$ and the $\Delta_i$ in reverse order.
Define the combined prefix of the removed masses by
\begin{gather*}
 H(t)=\frac{t+(t-d)_+}{n},\qquad d=(2a_1-n)_+,\\
 \lambda_0=H(a_1),\quad\lambda_m=H(n)-H(a_m),\quad
 \lambda_i=2\Delta_i/n\quad(0<i<m).
\end{gather*}
The $\lambda_i$ lie in $[0,b_i]$ and sum to $H(n)$, since $H$ has slope $2/n$
from $x_1$ onwards. If $d=0$, use whole-path averages. Otherwise
$\lambda_0=1$ uses the whole path, and every other removed mass uses the
suffix $[d,N]$, available since $2y_i-d\ge N$ for $i\ge1$. These choices
indeed give $H$ at all integer cuts.

The signed prefix $D(t)=2\sum_j P_j(t)-\sum_i(b_i-\lambda_i)K_i(t)-H(t)$
comes from a vector of total mass zero whose pairing with $f$ majorizes
$V(F)$ by \eqref{eq:output}. For $x_1<t\le x_m$ the bounds on $K_i$ give
\[
 -1+\frac2n\Big(a_1+\sum_{i<m}\Delta_i P_i(t)-t\Big)
 \le D(t)\le
 1+\frac2n\Big(a_1+\sum_{i<m}\Delta_i P_{i+1}(t)-t\Big).
\]
Thus $|D(t)|\le q$ by \eqref{eq:ordered}. At the remaining cuts
$1\le t\le N$, one has $D(t)=-1+H(a_1)-H(t)$ on the left and
$D(t)=1+H(a_m)-H(t)$ on the right. The differences have magnitude at
least $1/n$ and at most one. Summation against the jumps proves the result.
\end{proof}

\subsection*{Several peaks between the same contacts}
Return to the $k$ contact vertices of Section~\ref{sec:transfer}. In an
interior gap $e$ write the extremal chain between contacts as
$y_0<x_1<y_1<\cdots<x_d<y_d$, with $d$ noncontact peaks and $d+1$ valleys.
Put $t=\mu_e$, $X_i=F(y_i)-t$, $Z_i=F(x_i)-t$ and
\[
 G_e-t=\sum_{i=0}^d X_i-\sum_{i=1}^d Z_i.
\]
Then \eqref{eq:transfer-gaps} still holds by summation. Call a gap with
$d>0$ exceptional. In \eqref{eq:transfer-groups} one can reserve
$R_e=\max(X_0,X_d)$ in every exceptional gap, since the proof needs only
the first or last valley there. Ordinary gaps keep $R_j=G_j-\mu_j$.

\paragraph{A test using local minima.}
For each peak let $I_i=[l_i,r_i]$ be a maximizing ball at $x_i$. In this
test alone one may instead take the longest maximizing interval of the
cell as in Proposition~\ref{prop:two}: it has average at least $F(x_i)$ and
$l_i<y_{i-1}<(l_i+r_i)/2<y_i<r_i$. Write $K_i$ for the intersection of
the two inner balls $[l_i,2y_{i-1}-l_i]$ and $[2y_i-r_i,r_i]$. Set
\[
 E_e=\min_{1\le i\le d}\left\{
 \frac{\sum_{u\in K_i}(t-f(u))_+}{|I_i|}
 +\sum_{h<i}(Z_h-X_{h-1})+\sum_{h>i}(Z_h-X_h)\right\},
\]
with $E_e=0$ on ordinary gaps. If $2\sum_e E_e\le q\sum_jT_j$, then
\eqref{eq:bound} holds. In particular, one noncontact peak per exceptional
gap suffices if $f(u)\ge t$ at every vertex $u$ of $K_i$. This holds, for
example, if $K_i\subseteq[p_e,p_{e+1}]$, even for nested peak balls.

To see this, use a minimizing $i$ and denote the three terms inside the
braces by $E$ and two sums with total $L$. Then
$G_e-t=X_{i-1}+X_i-Z_i-L$. The two inner balls at $y_{i-1},y_i$ have
lengths $\alpha|I_i|,\beta|I_i|$ with $0<\alpha,\beta<1$. They overlap:
otherwise the uncovered vertices between the valleys have input at most
$F(x_i)$ and both inner averages are strictly smaller. Adding their sums
of $f-t$ and subtracting the sum on $K_i$ as in \eqref{eq:transfer-overlap}
gives $Z_i\le\alpha X_{i-1}+\beta X_i+E$.
If the grouping uses this gap moving right, then $f\ge t$ on $[p_e,N]$.
The outer ball at $y_i$ with left endpoint $l_i$ contains $I_i$ and
has length at most $(2-\beta)|I_i|$, giving $Z_i\le(2-\beta)X_i$. Adding shows
$2(G_e-t+E_e)\ge X_{i-1}$. The leftward case gives $X_i$ instead;
for the zero gap use either direction. Unused exceptional gaps give a
nonnegative left side from the inner balls alone. Thus the grouping
proof, using these particular valleys instead of the extreme ones, gives
$\sum_j\omega_j(G_j-\mu_j)+2\sum_e E_e\ge (J+B)/n$. This proves the test.

\paragraph{A bound independent of the number of peaks.}
Write $a=p_e$, $b=p_{e+1}$, $D=b-a+1$, $J_e=f(a)+f(b)-2t$.
Suppose every $I_i=[l_i,r_i]$ contains $[a,b]$. For each peak extend
its ball to the left by $2(x_i-y_{i-1})$ vertices and, separately, to
the right by $2(y_i-x_i)$ vertices. Let $\delta$ be the largest shortfall
$(t-f(s))_+$ on the added vertices and on the parts of $[a,2y_0-a]$ and
$[2y_d-b,b]$ outside $[a,b]$. Use zero shortfall off the path and for
an empty set. Then
\begin{equation}\label{eq:many}
 2D(G_e-t)\ge J_e-2(D-3)\delta.
\end{equation}
Indeed the two extensions are centered at the adjacent valleys. A sum
of $f-t$ with zero padding is bounded above by the untruncated length
times the valley excess, since the latter is nonnegative. In the left
estimate subtract $2(r_i-b)Z_i$ from both sides and bound the subtracted
term on the right using $Z_i\ge X_{i-1}$. In the right estimate subtract
$2(a-l_i)Z_i$ and use $Z_i\ge X_i$. Adding yields
\[
 2D Z_i\le (2b-2y_{i-1}+1)X_{i-1}+(2y_i-2a+1)X_i
             +2(y_i-y_{i-1})\delta.
\]
Summation leaves the terms $(2y_0-2a+1)X_0$ and $(2b-2y_d+1)X_d$
as lower bounds in $2D(G_e-t)$, less the summed error. Testing the two
endpoint balls in the definition of $\delta$ recovers $J_e$ with a total
error coefficient, including the extensions, of at most
\[
 2(y_d-y_0)+(2y_0-a-b)_++(a+b-2y_d)_+\le 2(D-3),
\]
since $a+1\le y_0\le y_d\le b-1$. This also works for $d=0$.
Consequently if each interior gap satisfies the containment hypothesis and
$2(D-3)\delta\le(1-D/n)J_e+DqT_e$, its output variation is at most $q$
times its input variation. The end gaps satisfy this automatically: the
prefix ending at $p_1$ gives $F(0)\ge\mu_0+(H_1-\mu_0)/(p_1+1)$, and
the output is monotone up to $p_1$; reflect at the other end.

\paragraph{Optimizing the error.}
In fact one can also use balls missing one or both contacts. Put
$h=f-t$, extended by zero, and abbreviate $h[c,d]=\sum_{s=c}^d h(s)$,
zero on empty intervals. For peak $i$ put $l=l_i$, $r=r_i$,
$p=x_i-y_{i-1}$ and $w=y_i-x_i$. Define
\begin{align*}
 U_i^-&=\min_{0\le j\le 2p}\{h[r-j+1,r]-h[l-2p+j,l-1]-2jX_{i-1}\},\\
 U_i^+&=\min_{0\le j\le 2w}\{h[l,l+j-1]-h[r+1,r+2w-j]-2jX_i\},\\
 U_i&=U_i^-+U_i^+-2(r-b)(Z_i-X_{i-1})-2(a-l)(Z_i-X_i).
\end{align*}
The minima are over the indicated integers only. Indeed $[l-2p+j,r-j]$ is centered at
$y_{i-1}$, so comparison with $[l,r]$ gives
$|I_i|Z_i\le (|I_i|+2p)X_{i-1}+U_i^-$. Reflect for $U_i^+$.
The same subtraction as above, now retaining the signed terms, replaces
$2(y_i-y_{i-1})\delta$ by $U_i$ in the bound on $2D Z_i$. Thus
\[
 2D(G_e-t)\ge J_e-\mathcal E_e,\qquad
 \mathcal E_e=\sum_i U_i+
 \sum_{s\in [a,2y_0-a]\setminus[a,b]}(-h(s))_+
 +\sum_{s\in [2y_d-b,b]\setminus[a,b]}(-h(s))_+.
\]
Taking $j=0$ in both minima under containment recovers
\eqref{eq:many}. Without containment, keep the last two terms of $U_i$,
which can now be positive.

There are two ways to sum this estimate. Locally one can require
$\mathcal E_e\le(1-D/n)J_e+DqT_e$ on every interior gap. Alternatively,
assign each gap its group sum from the proof of \eqref{eq:transfer-groups}
divided by $n$ (including $U/n$ at the zero gap and zero on unused gaps).
Reduce these nonnegative amounts to numbers $\rho_j$ summing to $J/n$,
possible since the original total is $(J+B)/n$. Ordinary gaps already
have $D_j\ge\rho_j$. On each exceptional gap it then suffices to have
\[
 J_e-\mathcal E_e+DqT_e\ge D\rho_e,
\]
since this gives $D_e\ge\rho_e$ in \eqref{eq:transfer-gaps}.
These two allocations cannot be interchanged gap by gap without checking
the total.

\paragraph{Arbitrarily many peaks in one gap with positive minimum.}
For an integer $m\ge1$ set $b=16(m+1)$ and $S=b+1+4m$. Translate the
path to $[-4m-2S,b+2S]$. Set both endpoints to zero and all interior
values to $t$, where $0<t\le S/2$. Add $4$ at each $-4j$ for $0\le j\le m$
and $b-3$ at $b$. The added mass is $S$, so the whole-path mean is at
least $t$. These spikes are precisely the contact peaks: near each left
spike (at distance at most one), a ball reaching $b$ has excess average
at most $S/b<2$, and otherwise excess $4$ is possible only on a spike
singleton. The spike at $b$ is the unique global maximum. No plateau
of height at most $t$ can be a peak.

At any $z\in[-4m,b]$ the shortest ball containing all spikes has excess
at least $S/(2S-1)>1/2$, whereas a ball reaching a path endpoint has
excess less than $1/2$. Thus $F(z)-t$ is the maximum, over consecutive
blocks of spikes with extreme positions $s,r$ and added mass $A$, of
\[
 \frac{A}{2\max(|z-s|,|z-r|)+1}.
\]
Indeed the shortest covering ball gives a lower bound, and any maximizing
ball contains such a block. Every spike position is a multiple of four,
so each block has an integer midpoint. At a peak, an attaining block must
be centered at that vertex: otherwise one step toward its midpoint strictly
increases the displayed expression. At a noncontact peak the two extreme
spikes therefore straddle its contact gap. Its shortest covering
ball contains both contacts. All extensions and endpoint tests above have
radius at most $2(S-1)$ about centers in $[-4m,b]$, so $\delta=0$.

Finally $z_j=(b-4j)/2$, $0\le j\le m$, are strict peaks in $(0,b)$.
At $z=z_j,z_j\pm1$ blocks only on the left give at most
$4(m+1)/(b-4m-1)<1$, and $b$ alone gives at most $(b-3)/(b-1)<1$.
A block from $-4i$ to $b$ gives
$(b+1+4i)/(b+1+4i+2|z-z_i|)$. Hence $F(z_j)=t+1$ and both neighbors
are strictly lower, as the $z_i$ are two units apart.

\subsection*{Translating intervals to ordinary gaps}
The following test permits many intersecting balls of the same radius.
For a peak $x_i$ of radius $R$ in exceptional gap $e$ form the two integer
intervals
\[
 I_i^-=[x_i-R,y_i-R-1],\qquad I_i^+=[y_{i-1}+R+1,x_i+R].
\]
Assign each $I_i^-$ to an ordinary gap $j<e$ with a chosen zero $s_j$ of
$f$ such that $\max I_i^-\le s_j$. Assign $I_i^+$ to an ordinary gap $j>e$
with $s_j\le\min I_i^+$. Use just one zero and one common radius per
receiving gap. Different receivers can use different radii.

\begin{proposition}
If all intervals admit such an assignment, then \eqref{eq:bound} holds.
Alternatively, in each exceptional gap one may assign just all its minus
intervals or just all its plus intervals, counting the chosen intervals
twice, or assign both types once as before. In this variant require two
distinct ordinary gaps containing zeros, each either an end gap or receiving
no doubled interval.
\end{proposition}
\begin{proof}
Put $L=2R+1$, $a_i=Z_i-X_i$, $b_i=Z_i-X_{i-1}$. Moving the ball to
the right valley loses just the minus interval from the original ball;
new entries are nonnegative and truncation can only decrease the divisor.
Thus $La_i\le\sum_{I_i^-}f$ and similarly $Lb_i\le\sum_{I_i^+}f$.
At a fixed receiver the minus intervals are disjoint, being translates
of the disjoint intervals $[x_i,y_i)$ by the same amount. The plus
intervals are likewise disjoint, and the two types can meet only at a zero.

Let $W$ be the total received input mass divided by $L$, counting each
interval once for now. For an interior receiver with valley $z$ and zero
$s=s_j$, we claim $W\le G_j+qT_j/2$. If $|z-s|\le R$, the radius-$R$
ball at $z$ contains all the intervals: each minus interval starts to the
right of $z-R$ and ends at or before $s$, and conversely for plus intervals.
If $s>z+R$, there are only minus intervals. Their earliest start $A$
satisfies $s<A+R$, as the source center is beyond the receiving gap.
If $A\le z$, cover the initial part by $[A,2z-A]$, of average at most
$G_j$ and ending before $s$; otherwise omit this ball. Every remaining
vertex is in $[z,s]$ and has input at most $G_j+T_j/2$ by
\eqref{eq:split-jordan}. The total length used is at most $s-A+1\le R$.
This proves the claim since $2R/L\le q$; reflect for $s<z-R$.
For the left end gap all received vertices lie at or before $s$ and have
input at most $T_0$, by passing through $s$ on the way to $p_1$. There
are at most $R$ such vertices, so $W\le qT_0/2$; reflect on the right.

Finally
\[
 2(t-G_e)=2\sum_i a_i-2X_0=2\sum_i b_i-2X_d
          =\sum_i(a_i+b_i)-X_0-X_d.
\]
For single assignments on both sides, reserve $\max(X_0,X_d)$ in each
exceptional gap and $G_j-\mu_j$ in ordinary gaps as above. The remaining
deficit at $e$ is at most $\sum_i(a_i+b_i)$ and is covered by the
receivers' bounds on $W$. In the variant, make no initial reservations.
The displayed identity bounds each deficit by its assigned sum with the
indicated multiplicities. At a receiver with doubled intervals charge at
most $2W$. Each of the two specified zero gaps still has at least $G_j$
left, since an end gap uses at most $qT_j$ and an interior one without
doubled intervals uses at most $G_j+qT_j/2$. Each $G_j$ dominates the
whole-path mean. Together they give at least $J/n$, since
$J\le2\sum_i H_i\le2\sum_s f(s)$. Apply \eqref{eq:transfer-gaps}.
\end{proof}

\section{Verification and methodology}
\paragraph{Regression checks.}
The auxiliary script \texttt{check\_structured.py} uses integer-scaled
averages. It tests \eqref{eq:bound} and its equality cases on
$\{-2,-1,0,1,2\}^n$ for $3\le n\le8$. On $\{0,1,2\}^n$ for
$3\le n\le10$ and on fixed-seed samples for $n=13,19,27,41,60$, it checks
\eqref{eq:transfer} and equality in \eqref{eq:bound} for the inputs it
recognizes under Theorem~\ref{thm:transfer}, Proposition~\ref{prop:two}
or Theorem~\ref{thm:overlap}. It takes leftmost representatives, including
the leftmost contact on each contact peak, and the smallest maximizing
radius at a chosen noncontact vertex. Failure of these choices to satisfy
the test does not exclude other choices. It also checks the partition and
prefix bounds in \eqref{eq:ordered} for two to five ordered balls on nine
vertices with singleton extremes and strictly increasing right endpoints,
and for their reflections, without requiring realization by an input.

For example, put $u=(0,0,56,0,0,0,0,11,10,10,10,11,0,0,0,0,56,0,0)$.
For the concatenation $(u,0,u)$ the three chosen balls are $[2,16]$,
$[16,22]$ and $[22,36]$, satisfying \eqref{eq:tails}, and $B=80$.
For $(0,1,0,0,0,0,0,0,1,1,1,1,0,0,0,1,0,0,2,0)$ the balls
$[1,11]$ and $[8,18]$ satisfy \eqref{eq:minima} but not \eqref{eq:tails},
and $B=3$. These are checks of individual inputs, not certificates for
arbitrary data.

\paragraph{The finite proof.}
The finite proof uses \texttt{anc/independent\_check.py} and the ten files \texttt{P03.jsonl} through \texttt{P12.jsonl} in \texttt{anc/certificates/}. From the \texttt{anc/} directory, with Python 3.10 or later, run
\begin{verbatim}
python -B independent_check.py
python -B independent_check.py --masks 11
python -B check_structured.py
\end{verbatim}
The first command checks all sizes and the second displays, in particular, the five pairs of tests above. The third runs the separate regression checks. The certificate checker reconstructs the balls from distances and uses only standard library integer operations for the mathematical tests. No optimizer, precomputed coverage counts or sampled input functions are needed for verification. The numerical search for weights is not part of the acceptance test.

OpenAI Codex (GPT-5 family) was used extensively for mathematical development, certificate verification, literature searches and drafting. OpenAI ChatGPT (6.3 Astra) was also used. The proof computation checks the finite certificates and the stated support reductions. Separate regression tests do not replace the analytic proofs. The manuscript has not undergone human review or formal verification in Lean. No claim of priority is made.

\end{document}